\documentclass[a4paper,11pt]{article}
\usepackage[margin=28mm,top=27mm,bottom=27mm,headheight=15pt,headsep=10mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo}
\usepackage{microtype,booktabs,enumitem,fancyhdr}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Synchronization and invariant laws for a stochastic SIS equation with fractional diffusion},pdfauthor={Beh Coulibaly and Idriss Olivier Bado}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\av}[1]{\langle #1\rangle_D}
\newcommand{\law}{\mathcal L}
\newcommand{\Lp}{\mathcal P}
\newcommand{\essinf}{\operatorname*{ess\,inf}}

\newcommand{\diag}{\iota}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Synchronization and invariant laws for a\\[3pt]
stochastic SIS equation with fractional diffusion\par}
\vspace{7pt}
\begin{tabular*}{0.95\linewidth}{@{\extracolsep{\fill}}cc@{}}
{\large Beh Coulibaly} & {\large Idriss Olivier Bado}\\[1pt]
{\small\href{mailto:beh.coulibaly@etu.univ-amu.fr}{beh.coulibaly@etu.univ-amu.fr}} &
{\small\href{mailto:idriss-olivier.BADO@etu.univ-amu.fr}{idriss-olivier.BADO@etu.univ-amu.fr}}
\end{tabular*}\par
\vspace{3pt}
{\small\itshape Aix-Marseille University, Marseille, France\par}
{\small I. O. Bado\enspace\href{https://orcid.org/0009-0001-2097-545X}{ORCID 0009-0001-2097-545X}\par}
\end{center}
\vspace{-3pt}
\begin{abstract}
We study an SIS equation with spectral fractional Neumann diffusion and multiplicative noise in the transmission rate. When one Brownian motion acts throughout the domain, every nonzero initial profile synchronizes almost surely with the scalar SIS diffusion for every positive dispersal rate. Above the persistence threshold we obtain an exponential bound on the synchronization error and classify all invariant laws. At the threshold, solutions converge to zero in probability while returning almost surely to arbitrarily small uniform neighbourhoods of both constant boundary profiles. For spatially varying noise we give a persistence criterion in terms of the spatially averaged variance. A nonzero constant noise component ensures that all nonzero initial states have the same limiting law and that there is at most one invariant probability off zero. The proofs combine comparison, negative moments of local averages and a coupling in natural scale.
\end{abstract}
\noindent{\small\textbf{Keywords.} Stochastic SIS model, fractional Neumann Laplacian, synchronization, invariant measures, stochastic persistence.\par}
\smallskip
\noindent{\small\textbf{Mathematics Subject Classification (2020).} Primary 60H15. Secondary 35R60, 37H30, 60J60, 92D30.\par}

\section{Introduction and main results}\label{sec:intro}
An infected individual in a susceptible--infected--susceptible (SIS) model becomes susceptible again upon recovery. If transmission fluctuates in the same way throughout the population, two locations experience the same environmental signal but may have very different initial infection levels. Does spatial dispersal eventually make the two infection levels agree, even when dispersal is slow?

Gray et al.~\cite{Gray} studied the stochastic transmission model for a single population. Xu~\cite{Xu} identified its extinction and recurrence regimes. Nguyen and Yin~\cite{NY} studied spatial SIS equations driven by noise, and Nguyen, Nguyen and Yin~\cite{NNY} obtained extinction and permanence criteria for a spatially inhomogeneous epidemic model. F\"oldes and Stacy~\cite{FS} developed a general criterion for persistence in infinite dimensions. Order and coupling play central roles in the synchronization results of Flandoli, Gess and Scheutzow~\cite{FGS} and Butkovsky and Scheutzow~\cite{BS}.

Here the infected density lies between zero and a fixed local population level. The noise vanishes at both endpoints, and zero is absorbing. We distinguish the invariant law at zero from the long-time law selected by a nonzero initial profile. We first state the results for common noise, then describe what survives when the noise depends on position.

\subsection{The equation}
Let $D\subset\R^d$ be a bounded connected domain with $C^2$ boundary. Write $H=L^2(D)$ with Lebesgue measure and define
\[
 E=\{v\in H:0\le v\le N\ \text{a.e.}\},\quad
 \av{v}=|D|^{-1}\int_D v(x)\dd x,\quad \diag(r)=r\one.
\]
We give $E$ the $H$ topology. Inequalities between profiles hold almost everywhere. Put $\bar v=\av v$, $m(v)=|D|\bar v$, and $Pv=v-\diag(\bar v)$. Fix $\kappa,\beta,\gamma,N>0$ and $0<\alpha\le2$. The spectral operator and its semigroup are
\[
 A=(-\Delta_{\rm Neu})^{\alpha/2},\qquad S_t=\exp(-\kappa t A).
\]
Let $(e_k)_{k\ge0}$ be a real orthonormal Neumann eigenbasis with $e_0=|D|^{-1/2}\one$, eigenvalues $0=\lambda_0<\lambda_1\le\cdots$, and $\mu_k=\lambda_k^{\alpha/2}$. Thus $Ae_k=\mu_ke_k$. The Markov semigroup $S_t$ preserves constants and integrals. The reaction and recovery terms change the infected mass.

On a filtered probability space with the usual conditions, let $(B^k)_{k\ge0}$ be independent standard Brownian motions. For $\sigma,q_k\ge0$ set
\begin{equation}\label{eq:rho}
 b_k(x)=\sigma\sqrt{q_k}\,e_k(x),\qquad
 \rho(x)=\sum_{k\ge0} b_k(x)^2,\qquad
 \rho_+=\|\rho\|_\infty<\infty.
\end{equation}
The stronger condition $\sum_kq_k\|e_k\|_\infty^2<\infty$ suffices. We write $\rho_-=\essinf_D\rho$, $\bar\rho=\av{\rho}$ and $s=b_0=\sigma\sqrt{q_0/|D|}$. We consider the It\^o equation
\begin{equation}\label{eq:model}
 \mathrm du_t=(-\kappa Au_t+f(u_t))\dd t+
          \sum_{k\ge0} b_k g(u_t)\dd B^k_t,\qquad u_0=v\in E,
\end{equation}
where $g(r)=r(N-r)$ and $f(r)=\beta g(r)-\gamma r$. Write $u^v$ for its solution and $\Lp_t$ for its transition semigroup. A probability on $E$ is called \emph{positive} if it assigns mass one to $E\setminus\{0\}$.

\subsection{A common environmental signal}
Suppose $s>0$ and $b_k=0$ for $k\ge1$. The constant profiles then evolve according to
\begin{equation}\label{eq:scalar}
 \mathrm dX_t=f(X_t)\dd t+\xi(X_t)\dd B^0_t,\qquad
 \xi(r)=s g(r),\qquad X_0=x.
\end{equation}
Write $X^x$ for this solution and put
\begin{equation}\label{eq:h}
 h(z)=\beta z-\gamma-\tfrac12 s^2 z^2,\qquad H_0=h(N).
\end{equation}
When $H_0>0$, let $\pi$ have the following density on $(0,N)$, with $Z$ the normalizing constant,
\begin{equation}\label{eq:pi}
 p(r)=Z^{-1}r^{a-1}(N-r)^{-a-3}
 \exp\!\left(-\frac{2\gamma}{s^2N(N-r)}\right),\qquad
 a=\frac{2H_0}{s^2N^2}.
\end{equation}

\begin{theorem}[Common noise]\label{thm:hom}
Let $v\in E\setminus\{0\}$ and $x\in(0,N]$. Drive \eqref{eq:model} and \eqref{eq:scalar} by the same Brownian motion. For every $\kappa>0$,
\begin{equation}\label{eq:synch}
 \|u^v_t-\diag(X_t^x)\|_\infty\longrightarrow0
 \quad\text{almost surely}.
\end{equation}
More precisely, the following assertions hold.
\begin{enumerate}
\item If $H_0<0$, both $t^{-1}\log m(u^v_t)$ and $t^{-1}\log\|u^v_t\|_\infty$ converge almost surely to $H_0$.
\item If $H_0=0$, then $\|u^v_t\|_\infty\to0$ in probability and almost surely
\[
 \frac1T\int_0^T\|u^v_t\|_\infty\dd t\longrightarrow0,\qquad
 \liminf_{t\to\infty}\|u^v_t\|_\infty=
 \liminf_{t\to\infty}\|u^v_t-\diag(N)\|_\infty=0.
\]
In this case $t^{-1}\log m(u^v_t)\to0$ almost surely.
\item If $H_0>0$, then $\law(u^v_t)\Rightarrow\diag_\#\pi$ and almost surely
\begin{equation}\label{eq:chi}
 \limsup_{t\to\infty}\frac1t\log\|u^v_t-\diag(X_t^x)\|_\infty\le
 \chi:=-\frac12\int_0^N
 \left(\xi'(r)+\xi(r)\frac{p'(r)}{p(r)}\right)^2p(r)\dd r<0 .
\end{equation}
Here $\log0=-\infty$. The empirical laws $T^{-1}\int_0^T\delta_{u^v_t}\dd t$ converge weakly almost surely to $\diag_\#\pi$.
\end{enumerate}
For $H_0\le0$ the only invariant probability is $\delta_0$. For $H_0>0$ the invariant probabilities are precisely
\[
 \theta\delta_0+(1-\theta)\diag_\#\pi,\qquad 0\le\theta\le1.
\]
\end{theorem}

At criticality the time spent above a fixed infection level has asymptotic proportion zero, although the entire profile can return arbitrarily close to $N$. The proof uses the distance between two scalar solutions in a scale coordinate. A separate estimate on $\E\|Pu_t\|_2^2$ gives a finite-time bound under a stronger dissipation condition.

\subsection{Spatially varying noise}
We allow all the coefficients in \eqref{eq:rho} and retain $s$ as the amplitude of the constant mode. Set
\[
 \Lambda=\max_{0\le z\le N}h(z),\qquad
 H_{\rm av}=\beta N-\gamma-\tfrac12N^2\bar\rho .
\]
\begin{theorem}[General covariance]\label{thm:inh}
For $v\in E\setminus\{0\}$ the mass is positive at every finite time almost surely, and
\begin{equation}\label{eq:upper}
 \limsup_{t\to\infty}t^{-1}\log m(u^v_t)\le\Lambda
 \quad\text{almost surely}.
\end{equation}
If $H_{\rm av}>0$, a positive invariant probability exists and
\begin{equation}\label{eq:persist}
 \liminf_{T\to\infty}\frac1T\int_0^T\overline{u^v_t}\dd t
 \ge \frac{H_{\rm av}}{\beta-N\rho_-/2}>0\quad\text{almost surely}.
\end{equation}
If $s>0$, the laws from all nonzero initial profiles converge in quadratic Wasserstein distance on $H$ to a common invariant probability $\nu$. Either $\nu=\delta_0$ and there is no positive invariant probability, or $\nu$ is the unique positive invariant probability. The first case holds if $\Lambda\le0$ and the second if $H_{\rm av}>0$.
\end{theorem}

The criteria in Theorem~\ref{thm:inh} are sufficient. For example, $N=1$, $\beta=2$, $\gamma=0.4$ and $s=2$ give $\Lambda=0.1$ but $H_0=-0.4$. The scalar comparison in Theorem~\ref{thm:hom} recovers the exact sign criterion in that case.

\section{Construction and comparison}\label{sec:order}

The Neumann heat semigroup $T_r=\exp(r\Delta_{\rm Neu})$ is symmetric, positivity preserving and conservative. By subordination \cite{SSV},
\begin{equation}\label{eq:sub}
 S_t=\int_0^\infty T_r\,\omega_t(\mathrm dr),\qquad
 \int_0^\infty e^{-zr}\,\omega_t(\mathrm dr)=e^{-\kappa t z^{\alpha/2}}.
\end{equation}
For $\alpha=2$, $\omega_t=\delta_{\kappa t}$. These formulas give the stated Markov properties of $S_t$. They also explain the restriction $\alpha\le2$ in the order argument.

\begin{prop}\label{prop:wp}
Equation \eqref{eq:model} has a unique global mild solution with continuous $H$-valued paths in $E$. If $v\le w$, then $u^v_t\le u^w_t$ simultaneously for all $t\ge0$ almost surely when the driving Brownian motions agree. The process is Feller on $E$.
\end{prop}

\begin{proof}
Write $c(r)=(r\vee0)\wedge N$, $F=f\circ c$ and $G(z)\epsilon_k=b_k(g\circ c)(z)$, where $(\epsilon_k)$ is the standard basis of $\ell^2$. The pointwise map $F$ is bounded and Lipschitz as a map $H\to H$. The operator $G(z):\ell^2\to H$ satisfies
\[
 \|G(z)-G(y)\|_{\HS}^2
 =\int_D \rho\,|(g\circ c)(z)-(g\circ c)(y)|^2\dd x
 \le N^2\rho_+\|z-y\|_2^2.
\]
It is uniformly bounded in Hilbert--Schmidt norm. With $B$ denoting the cylindrical Brownian motion with coordinates $B^k$, the Lipschitz theory of \cite{DPZ} gives a unique continuous mild solution
\begin{equation}\label{eq:mild}
 u_t=S_tv+\int_0^t S_{t-r}F(u_r)\dd r+
               \int_0^t S_{t-r}G(u_r)\dd B_r.
\end{equation}
The same estimates give $\E\|u^v_t-u^w_t\|_2^2\le C_T\|v-w\|_2^2$ for $t\le T$.

To check the order, replace $A$ by the bounded operator
\[
 J_n=(I+A/n)^{-1}=\int_0^\infty e^{-r}S_{r/(\kappa n)}\dd r,
 \qquad A_n=n(I-J_n).
\]
For every convex differentiable $\varphi$ with at most linear growth of $\varphi'$,
\begin{equation}\label{eq:jensen}
 (\varphi'(z),A_nz)_H
 \ge n\int_D[\varphi(z)-\varphi(J_nz)]\dd x\ge0 .
\end{equation}
The second inequality follows from Jensen's inequality and conservation of the integral.

For clarity, the bounded equations admit the following spatial It\^o calculation. If $\mathrm dz=(-\kappa A_nz+b)\dd t+K\dd B$, with square-integrable coefficients on finite time intervals, apply the real It\^o formula at almost every point and integrate. For $\varphi\in C^2$ with bounded second derivative this gives
\begin{align}
 \mathrm d\int_D\varphi(z)\dd x
 &=\left[-\kappa(\varphi'(z),A_nz)_H+(\varphi'(z),b)_H
 +\tfrac12\int_D\varphi''(z)\sum_k |K\epsilon_k|^2\dd x\right]\dd t
 \notag\\
 &\quad + (K^*\varphi'(z),\mathrm dB)_{\ell^2}.
 \label{eq:ito}
\end{align}
Indeed, the rows of $K$ are in $L^2$ in space, time and probability with values in $\ell^2$. The integrated equation supplies scalar continuous versions for almost every spatial point by stochastic Fubini. The drift and trace terms are integrable by Cauchy--Schwarz and the bound on $\varphi''$. For the stochastic term one can first truncate $\varphi'$ smoothly and then localize at $\sup_{r\le t}\|z_r\|_2+\int_0^t\|K_r\|_{\HS}^2\dd r\le R$. The bound $\|K^*\varphi'(z)\|_{\ell^2}\le C\|K\|_{\HS}(1+\|z\|_2)$ permits removal of the truncation, then of the stopping time. In particular no twice Fr\'echet differentiability assertion for an integral functional on $H$ is required.

For $z=u^{v,n}-u^{w,n}$ take smooth convex approximations to $(r^+)^2$, with value and derivative zero at zero and second derivatives $2\vartheta(jr)$, where $0\le\vartheta\le1$ is smooth, zero on $(-\infty,0]$ and one on $[1,\infty)$. Use \eqref{eq:jensen}, take expectations and let $j\to\infty$. Dominated convergence and the pointwise coefficient bounds yield
\[
 \E\|z_t^+\|_2^2\le\|(v-w)^+\|_2^2+
 (2\operatorname{Lip}F+N^2\rho_+)\int_0^t\E\|z_r^+\|_2^2\dd r .
\]
The stochastic integral has mean zero since $G$ is bounded and the solutions have finite second moments on bounded time intervals. Gronwall's lemma proves comparison. Zero solves the equation. For $z=u^{v,n}-\diag(N)$ the drift $F$ equals $-\gamma N$ on $\{z>0\}$ and the noise vanishes there. The same argument yields $0\le u^{v,n}\le N$.

Finally, $e^{-\kappa tA_n}$ converges strongly to $S_t$, uniformly on compact time intervals, by the spectral multipliers $n\mu_k/(n+\mu_k)$. Subtract the mild equations, split each convolution at the coefficients of $u$, and apply the It\^o isometry and Cauchy--Schwarz. This gives
\[
 \E\|u^{v,n}_t-u^v_t\|_2^2\le o_n(1)
  +C_T\int_0^t\E\|u^{v,n}_r-u^v_r\|_2^2\dd r
 \qquad(0\le t\le T).
\]
The error is uniform by dominated convergence, also in Hilbert--Schmidt norm by summing over columns. The closed order cone passes comparison and the two bounds to the limit at rational times. Continuity gives them at all times. The clipping is now inactive, and the stability estimate yields the Feller property.
\end{proof}

\begin{lemma}[Energy and tightness]\label{lem:energy}
For a constant $C$ independent of $T$ and $v\in E$,
\begin{equation}\label{eq:energy}
 2\kappa\,\E\int_0^T\|A^{1/2}u^v_t\|_2^2\dd t
 \le\|v\|_2^2+CT.
\end{equation}
Consequently the probabilities $\Pi_T^v=T^{-1}\int_0^T\law(u^v_t)\dd t$, $T\ge1$, are tight on $E$, and all their weak limit points as $T\to\infty$ are invariant.
\end{lemma}

\begin{proof}
Project the mild equation onto the first $j+1$ eigenfunctions. The projected coordinates solve ordinary It\^o equations with forcing evaluated at $u^v$. In the squared norm identity, the drift and trace contributions are bounded above by $2\|u^v\|_2\|f(u^v)\|_2+\|G(u^v)\|_{\HS}^2\le C$. Taking expectations and letting $j\to\infty$ in the energy sum proves \eqref{eq:energy} by monotone convergence. On $E$, the sublevel sets of $\sum_k\mu_k|(v,e_k)_H|^2$ are compact in $H$ by the uniform tail bound and closedness. Markov's inequality gives tightness. For $F_0\in C_b(E)$, the difference between $\Pi_T^v(\Lp_r F_0)$ and $\Pi_T^v(F_0)$ is at most $2r\|F_0\|_\infty/T$. The Feller property gives invariance in the limit, as in the Krylov--Bogoliubov argument \cite{Erg}.
\end{proof}

\section{Strict positivity from nonzero initial data}\label{sec:pos}

The order argument alone gives a zero lower bound when $v$ vanishes on a set of positive measure. To improve it we test the mild equation against a local average propagated backwards by the semigroup.

\begin{lemma}[Smoothing at a fixed time]\label{lem:smooth}
There is a $\delta>0$ such that $u^v_t$ has a $C^\delta(\overline D)$ version at each fixed $t>0$. For $t\ge1$ these versions have tight laws in $C(\overline D)$, uniformly over $v\in E$. The same assertions hold with $f$ replaced by $r\mapsto-\gamma r$.
\end{lemma}

\begin{proof}
Wang and Yan \cite[Theorem 1.1]{WY} prove $\|\nabla T_r\|_{1\to\infty}\le C r^{-(d+1)/2}$. For $p>0$ subordination gives
\[
 \int_0^\infty r^{-p}\,\omega_t(\mathrm dr)
 =\frac1{\Gamma(p)}\int_0^\infty z^{p-1}e^{-\kappa t z^{\alpha/2}}\dd z
 =C_{p,\alpha,\kappa}t^{-2p/\alpha}.
\]
Using boundedness of $D$, subordination gives $\|\nabla S_t\|_{\infty\to\infty}\le C t^{-L}$ with $L=(d+1)/\alpha$. The $C^2$ boundary allows a uniform local path-length bound by a constant times the Euclidean distance, by flattening the boundary in finitely many charts. Interpolating the gradient bound with the sup norm contraction yields, for $0<t\le1$ and $0<\theta<1/(2L)$,
\begin{equation}\label{eq:increment}
 |S_t h(x)-S_t h(y)|\le C_\theta |x-y|^\theta t^{-L\theta}\|h\|_\infty .
\end{equation}
For $\ell^2$-valued $h$ the estimate holds in the $\ell^2$ norm by testing against unit vectors.

Apply \eqref{eq:mild} over the final interval of length $\ell=\min(t,1)$. The drift is bounded and the noise row $(b_k g(u))_k$ is bounded in $\ell^2$ by $N^2\sqrt{\rho_+}/4$. Thus the integrals defining the pointwise version agree with the $H$-valued integrals by stochastic Fubini. For each $p\ge2$, \eqref{eq:increment} and the Burkholder--Davis--Gundy inequality give
\[
 \E|u^v_t(x)-u^v_t(y)|^p
 \le C_p |x-y|^{p\theta}
 \left[\ell^{-pL\theta}+
 \left(\int_0^\ell r^{-L\theta}\dd r\right)^p+
 \left(\int_0^\ell r^{-2L\theta}\dd r\right)^{p/2}\right].
\]
Both integrals are finite. Choose $p$ with $p\theta>d$ and $0<\delta<\theta-d/p$. The spatial Kolmogorov continuity estimate in finitely many charts gives a finite $p$th moment of the $C^\delta$ norm, uniformly for $t\ge1$. Compact embedding into $C(\overline D)$ proves tightness. The modified drift is bounded on the same invariant interval.
\end{proof}

\begin{lemma}[Inverse moments]\label{lem:positive}
If $v\ne0$, then for each fixed $t>0$ the continuous version satisfies
\[
 \min_{x\in\overline D}u^v_t(x)>0\quad\text{a.s.}
\]
For every $p>0$ and $x\in\overline D$,
\begin{equation}\label{eq:inv}
 \E[u^v_t(x)^{-p}]
 \le (S_tv(x))^{-p}
 \exp\!\left[\left(p\gamma+\tfrac12 p(p+1)N^2\rho_+\right)t\right].
\end{equation}
\end{lemma}

\begin{proof}
For $r>0$, $T_r v$ is strictly positive on $\overline D$. Interior positivity follows from connectedness and the strong maximum principle. A boundary minimum of zero would, by the parabolic boundary point lemma, contradict the Neumann condition. One can apply this argument from time $r/2$, since the nonnegative heat solution retains its positive integral. By \eqref{eq:sub}, $\omega_t(\{0\})=0$, so $S_t v$ is positive everywhere and has a positive minimum by continuity.

Fix $t>0$ and $0\le\psi\in H$ with $\int_D\psi=1$. For $0\le r\le t$ set
\[
 Z_r=(S_{t-r}u^v_r,\psi)_H,\qquad \psi_r=S_{t-r}\psi .
\]
Applying $S_{t-r}$ in the mild formula at time $r$ and using symmetry gives
\[
 \mathrm d Z_r=(f(u_r),\psi_r)_H\dd r+
        \sum_k(b_kg(u_r),\psi_r)_H\dd B^k_r,\qquad Z_0=(S_tv,\psi)_H .
\]
Here and below we omit the superscript $v$ when unambiguous. Since $\psi_r\ge0$, the drift lies between $-\gamma Z_r$ and $(\beta N-\gamma) Z_r$. The $\ell^2$ norm of the noise vector is at most
$\sqrt{\rho_+}(g(u_r),\psi_r)_H\le N\sqrt{\rho_+}Z_r$.
Divide these coefficients by $Z_r$ on $\{Z_r>0\}$ and set the ratios to zero otherwise. Both original coefficients vanish when $Z_r=0$. Thus $Z$ solves a scalar linear equation with bounded adapted coefficients $a_r,c_r$ and equals
\begin{equation}\label{eq:exp}
 Z_r=Z_0\exp\!\left\{
 \int_0^r(a_z-\tfrac12\|c_z\|_{\ell^2}^2)\dd z+
 \int_0^r(c_z,\mathrm dB_z)_{\ell^2}\right\}.
\end{equation}
The exponential martingale for $-pc$ has expectation one, giving the right side of \eqref{eq:inv} with $Z_t,Z_0$ in place of $u_t(x),S_tv(x)$. Let $\psi$ be the normalized indicator of $D\cap B(x,1/j)$. Continuity and Fatou's lemma prove \eqref{eq:inv}.

Take $\delta$ as in Lemma~\ref{lem:smooth} and $p>d/\delta$. By Tonelli's theorem and \eqref{eq:inv}, the integral of $u_t^{-p}$ over $D$ is finite almost surely. A zero at $x_0\in\overline D$ would give $u_t(x)\le C|x-x_0|^\delta$. An interior cone at $x_0$ would then give a divergent integral.
\end{proof}

The assertion concerns each fixed positive time. In the common-noise proof we use it only at time one. For integration over time the almost-everywhere assertion follows directly by Fubini's theorem.

\section{Extinction and persistence for spatial noise}\label{sec:general}

\subsection{The logarithm of the mass}
Taking the inner product with $\one$ in \eqref{eq:mild} eliminates the diffusion. Write $m_t=m(u_t)$ and define
\[
 R_t=\frac{\int_D g(u_t)\dd x}{m_t},\qquad
 C_{k,t}=\frac{\int_D b_k g(u_t)\dd x}{m_t}
\]
when $m_t>0$, setting both ratios to zero otherwise. Then $0\le R_t\le N$ and
\begin{equation}\label{eq:mass}
 \mathrm dm_t=m_t\big[(\beta R_t-\gamma)\dd t+(C_t,\mathrm dB_t)_{\ell^2}\big],
 \qquad s^2 R_t^2\le\|C_t\|_{\ell^2}^2\le\rho_+ R_t^2 .
\end{equation}
The lower bound uses the constant mode and the upper bound follows by the triangle inequality in $\ell^2$. As in \eqref{eq:exp}, the linear equation gives strict positivity simultaneously for all finite times when $m_0>0$. Hence
\[
 \log(m_t/m_0)\le\int_0^t h(R_r)\dd r+M_t,\qquad
 M_t=\int_0^t(C_r,\mathrm dB_r)_{\ell^2}.
\]
Because $[M]_t\le N^2\rho_+t$, the strong law for continuous martingales gives $M_t/t\to0$ almost surely. This proves \eqref{eq:upper}. In particular, if $\Lambda<0$, the mass decays exponentially and $\|u_t\|_2^2\le Nm_t$ implies convergence to zero in $H$.

\subsection{The spatial average of the logarithm}
The other direction uses a different functional. Write
\[
 \ell_\eps(z)=\av{\log(z+\eps)},\qquad
 D_\eps(x,r)=\frac{f(r)}{r+\eps}
       -\frac{\rho(x)}2\left(\frac{g(r)}{r+\eps}\right)^2,\qquad
 K_{\eps,k}(z)=\av{\frac{b_k g(z)}{z+\eps}} .
\]
For $\eps>0$, apply \eqref{eq:ito} to the bounded-generator approximation with the convex function $-\log(r+\eps)$, extended outside $[0,N]$ with continuous bounded nonnegative second derivative. By \eqref{eq:jensen} the diffusion contributes a nonnegative term to $\ell_\eps$. Passing to the mild solution gives, for $1\le t$,
\begin{equation}\label{eq:log}
 \ell_\eps(u_t)-\ell_\eps(u_1)\ge
 \int_1^t\av{D_\eps(\cdot,u_r)}\dd r+
 \int_1^t(K_\eps(u_r),\mathrm dB_r)_{\ell^2}.
\end{equation}
Indeed, for fixed $\eps$ all scalar functions of $u$ here are Lipschitz on $[0,N]$ with uniform bounds in $x$. For the noise vector, spatial Cauchy--Schwarz bounds the squared difference by
$\rho_+\av{|g(z)/(z+\eps)-g(y)/(y+\eps)|^2}$.
The convergence in Proposition~\ref{prop:wp} thus gives convergence of drifts in $L^1$ and of martingales in $L^2(\Omega;C[1,T])$ by Doob's inequality. First take rational endpoints and then use continuity.

For $\eps\downarrow0$, $|f(r)|/(r+\eps)\le\beta N+\gamma$ and $g(r)/(r+\eps)\le N$. Lemma~\ref{lem:positive} and Fubini give $u_r(x)>0$ for almost every $(\omega,r,x)$ on each finite interval after time one. Dominated convergence sends the integrated drift to the integral of
\[
 D_0(x,u)=\beta(N-u)-\gamma-\tfrac12\rho(x)(N-u)^2.
\]
The same argument in the squared vector bound sends the martingale integrand to $K_{0,k}(u)=\av{b_k(N-u)}$ in $L^2(\Omega\times[1,T];\ell^2)$. Thus along a single subsequence the integrated drifts and martingales converge uniformly almost surely on every bounded interval. Since $\ell_\eps(u_1)\to\av{\log u_1}>-\infty$ and $\ell_\eps(u_t)\le\log(N+\eps)$, \eqref{eq:log} implies
\begin{equation}\label{eq:finalLog}
 \log N-\av{\log u_1}\ge\int_1^t\av{D_0(\cdot,u_r)}\dd r+L_t,\qquad
 L_t=\int_1^t(K_0(u_r),\mathrm dB_r)_{\ell^2}.
\end{equation}
This upper bound on the terminal logarithm avoids any need for uniform inverse moments as $t\to\infty$.

For $0\le u\le N$, $2Nu-u^2\ge Nu$, so
\[
 \av{D_0(\cdot,u)}\ge H_{\rm av}-(\beta-N\rho_-/2)\bar u .
\]
If $H_{\rm av}>0$, then $\beta-N\rho_-/2\ge\beta-N\bar\rho/2>\gamma/N$. As $[L]_t\le N^2\rho_+(t-1)$, division of \eqref{eq:finalLog} by $t$ proves \eqref{eq:persist}. One can also replace $\rho$ by $\rho_+$ before expanding the square. This yields the additional bound
\begin{equation}\label{eq:worst}
 \liminf_{T\to\infty}\frac1T\int_0^T\bar u_t\dd t
 \ge\frac{\beta N-\gamma-N^2\rho_+/2}{\beta-N\rho_+/2}
\end{equation}
when its numerator is positive. In that range both bounds apply.

By Lemma~\ref{lem:energy}, some $\Pi^v_{T_j}$ with $T_j\to\infty$ converge weakly to an invariant probability $\mu$. The map $z\mapsto\bar z$ is bounded and continuous on $E$. Fatou's lemma and \eqref{eq:persist} give
$\int_E\bar z\,\mu(\mathrm dz)\ge H_{\rm av}/(\beta-N\rho_-/2)>0$.
In particular $\mu\ne\delta_0$. Since zero is absorbing and \eqref{eq:mass} prevents entry into zero, normalizing the restriction of $\mu$ to $E\setminus\{0\}$ gives a positive invariant probability.

\subsection{Uniqueness when the noise has a constant component}\label{sec:uni}
We next prove the convergence assertion of Theorem~\ref{thm:inh}. Let $W_2$ be the quadratic Wasserstein distance induced by $\|\cdot\|_2$. The space of probabilities on $E$ is complete for $W_2$ because $E$ is closed in $H$ and bounded. Define
\[
 a_t(v)=\E\,\overline{u^v_t},\qquad A_t=a_t(\diag(N)),\qquad
 \nu_t=\law(u^{\diag(N)}_t).
\]
If $y\le z$ in $E$, then $\|z-y\|_2^2\le N|D|(\bar z-\bar y)$. Start one process at $\diag(N)$ and a second at an independent draw from $\nu_r$, then use the same future noise. Order and the Markov property give
\begin{equation}\label{eq:Wass}
 W_2^2(\nu_t,\nu_{t+r})\le N|D|(A_t-A_{t+r}) .
\end{equation}
Thus $A_t$ is decreasing and $\nu_t$ has a limit $\nu$ in $W_2$. The Feller property makes $\nu$ invariant. Up to this point no assumption on the constant mode was needed.

Suppose now $s>0$. We show that for every $c\in(0,N)$,
\begin{equation}\label{eq:low}
 p_c:=\nu\{z:z\le\diag(c)\}>0.
\end{equation}
Start with law $\nu$ independently of the noise. On a finite interval $[0,T]$ change the probability measure by the strictly positive density
\[
 \exp\!\left(-\frac{\beta}{s}B^0_T-\frac{\beta^2}{2s^2}T\right).
\]
Under the new law $\widetilde B^0_t=B^0_t+(\beta/s)t$ is Brownian and the other coordinates are unchanged and independent. Substitution cancels $\beta g$ in the drift. The resulting process $\widetilde u$ has $\E\overline{\widetilde u_t}=e^{-\gamma t}\int\bar z\,\nu(\mathrm dz)$. Its laws for $t\ge1$ are tight in $C(\overline D)$ by Lemma~\ref{lem:smooth}. Any limit along $t\to\infty$ is supported on continuous nonnegative functions of zero integral, hence equals $\delta_0$. For some finite $T$, the event $\{\widetilde u_T\le\diag(c)\}$ therefore has positive probability. Equivalence on this finite interval and stationarity under the original law prove \eqref{eq:low}.

Write $a_\infty=\int\bar z\,\nu(\mathrm dz)=\lim_t A_t$. By invariance and comparison,
\[
 a_\infty=\int_E a_t(z)\,\nu(\mathrm dz)
 \le p_c\,a_t(\diag(c))+(1-p_c)A_t .
\]
Consequently $0\le A_t-a_t(\diag(c))\le (A_t-a_\infty)/p_c\to0$. For $v\ne0$, use the Markov property at time one to get
\[
 a_{t+1}(v)\ge\Prob\{u^v_1\ge\diag(c)\}\,a_t(\diag(c)).
\]
First let $t\to\infty$, then $c\downarrow0$. Lemma~\ref{lem:positive} and $a_{t+1}(v)\le A_{t+1}$ give $a_t(v)\to a_\infty$. The same ordered coupling as in \eqref{eq:Wass} now yields
\[
 W_2^2(\law(u^v_t),\nu_t)\le
 \E\|u^{\diag(N)}_t-u^v_t\|_2^2\le N|D|(A_t-a_t(v))\longrightarrow0 .
\]
Every positive invariant law must equal $\nu$ by bounded convergence against continuous tests. If $\nu\ne\delta_0$, its normalized restriction off zero is such a law, so $\nu$ itself is positive. This proves the dichotomy.

\subsection{The borderline mass estimate}
It remains to examine $\Lambda=0$. In fact for any $s\ge0$, if $\Lambda\le0$ the only invariant probability is $\delta_0$. To see this, suppose a positive stationary solution exists. Its log mass has bounded drift
\[
 d_t=\beta R_t-\gamma-\tfrac12\|C_t\|_{\ell^2}^2\le h(R_t)\le0
\]
and a martingale part with bounded bracket rate. Thus $\log m_t-\log m_0$ is integrable. Its expectation is zero, even if the individual logarithms are not integrable. Indeed truncate each logarithm from below at $-j$ and use stationarity, then dominate the difference by $|\log m_t-\log m_0|$. It follows that $d_t=0$ almost everywhere in time and probability.

For $s=0$ and $\Lambda\le0$ we have $\beta N\le\gamma$, and $R_t=N-\|u_t\|_2^2/m_t<N$ gives a contradiction. For $s>0$, equality forces $\Lambda=0$ and $R_t=z_*$ at the unique maximizer of the strictly concave function $h$. Here $z_*>0$ since $h(0)=-\gamma$. Equality in the lower variance bound in \eqref{eq:mass} forces all coordinates $C_{k,t}$ except $k=0$ to vanish. Hence $\log m_t=\log m_0+s z_* B^0_t$, contradicting $m_t\le N|D|$ almost surely for all $t$. This rules out every positive invariant law. By restriction off zero it rules out all invariant laws except $\delta_0$. The upper law in \eqref{eq:Wass} must then converge to $\delta_0$, and comparison gives convergence to zero in probability in $H$ from every initial state. This completes the proof of Theorem~\ref{thm:inh}.\hfill$\square$

\begin{cor}\label{cor:syncL2}
If $s>0$ and $v,w\in E\setminus\{0\}$, then solutions driven by the same noise satisfy $\E\|u^v_t-u^w_t\|_2^2\to0$.
\end{cor}
\begin{proof}
Apply the last bound in Section~\ref{sec:uni} to both profiles and use the triangle inequality.
\end{proof}

\begin{remark}[Spatial support]
If $b_k\ne0$ for some $k\ge1$, a positive invariant law cannot be supported entirely on constant profiles. Otherwise an initially stationary path would be constant in space at all times by continuity in $H$. Write it as $\diag(Y_t)$. Its $k$th Fourier coordinate is identically zero, yet has quadratic variation $\sigma^2q_k\int_0^t g(Y_r)^2\dd r$. Thus the continuous process $Y$ takes values in $\{0,N\}$, forcing it to stay at one endpoint. Positivity excludes zero and $f(N)=-\gamma N$ excludes $N$.
\end{remark}

\section{The scalar diffusion under a common noise}\label{sec:scalar}

We now assume $s>0$ and $b_k=0$ for all $k\ge1$. We recall the scalar threshold calculation \cite{Gray,Xu} in coordinates suited to the coupling of two solutions. In particular, the scale function will be used a second time to study the distance between trajectories.

\subsection{Boundary behaviour, scale and speed}
Zero is absorbing. For $x>0$, the equation for $X=X^x$ is multiplicative with bounded relative coefficients, so $X_t>0$ at every finite time. At the other endpoint set $V=N-X$. Then
\[
 \mathrm dV=\gamma N\dd t-(\gamma+\beta X)V\dd t-sXV\dd B^0 .
\]
If $\mathcal E$ denotes the strictly positive solution of the homogeneous linear part with $\mathcal E_0=1$, variation of constants gives
\[
 V_t=\mathcal E_t\left(V_0+\gamma N\int_0^t\mathcal E_r^{-1}\dd r\right)>0
 \qquad(t>0).
\]
Thus $N$ can serve as an initial point, enters the interior immediately and cannot carry stationary mass. The interior cannot reach either boundary.

For $0<X<N$ introduce $Y=\log(X/(N-X))$, $l(y)=Ne^y/(1+e^y)$ and $\tau=sN$. Direct application of It\^o's formula gives
\begin{equation}\label{eq:logit}
 \mathrm dY_t=F_0(Y_t)\dd t+\tau\dd B^0_t,\qquad
 F_0(y)=H_0+\tau^2\frac{e^y}{1+e^y}-\gamma e^y .
\end{equation}
A scale function $S$ with $S(0)=0$ and the corresponding speed density $m_s$ are given by
\begin{equation}\label{eq:scale}
 S'(y)=e^{-ay}(1+e^y)^{-2}\exp(2\gamma e^y/\tau^2),\qquad
 m_s(y)=\frac{2}{\tau^2 S'(y)},\qquad a=2H_0/\tau^2 .
\end{equation}
Here $S$ without a time subscript denotes scalar scale. In fact $S''/S'=-2F_0/\tau^2$. The scale has infinite limit at $+\infty$ and the speed has finite mass there. At $-\infty$, $S'(y)\sim e^{-ay}$.

One can also read off the entrance classification explicitly. For the inaccessible right endpoint, the entrance test \cite{IM} is
\[
 \int_0^\infty S'(y)\left(\int_y^\infty m_s(z)\dd z\right)\dd y<\infty .
\]
The integrand is asymptotic to $e^{-y}/\gamma$ by l'H\^opital's rule applied to the speed tail and $e^{-y}/S'(y)$. For the left endpoint the analogous integral over $(-\infty,0)$ uses the speed mass of $(-\infty,y)$. This mass is infinite for $a\le0$. For $a>0$ its product with $S'(y)$ tends to $2/(a\tau^2)$ at $-\infty$. Thus $N$ is an entrance boundary and zero is natural for the interior diffusion, with the absorbing extension used here.

\begin{lemma}\label{lem:regime}
For every $x>0$ in $[0,N]$ the following alternatives hold.
\begin{enumerate}
\item For $H_0<0$, $X^x_t\to0$ almost surely and $t^{-1}\log X^x_t\to H_0$ almost surely.
\item For $H_0=0$ the interior diffusion is null recurrent. Almost surely its empirical laws on $[0,N]$ converge to $\delta_0$ and $t^{-1}\log X^x_t\to0$.
\item For $H_0>0$ the interior diffusion is positive recurrent with unique invariant probability $\pi$ given by \eqref{eq:pi}. Its empirical laws converge to $\pi$ almost surely.
\end{enumerate}
For $H_0\le0$ there is no interior invariant probability. For fixed positive initial states the laws at time $t$ converge to $\delta_0$ when $H_0\le0$ and to $\pi$ when $H_0>0$.
\end{lemma}

\begin{proof}
For $H_0<0$, $S(-\infty)$ is finite. The nonnegative local martingale $S(Y_t)-S(-\infty)$ converges to a finite limit and has finite total quadratic variation almost surely, by the continuous martingale time-change theorem. A strictly positive limit would force $Y_t$ to converge to a finite real point. This contradicts finiteness of $\tau^2\int_0^\infty S'(Y_r)^2\dd r$. Hence $Y_t\to-\infty$. In particular there is no stationary law in the interior. The identity
\begin{equation}\label{eq:scalarlog}
 \log X_t=\log x+\int_0^t h(N-X_r)\dd r+
                       s\int_0^t (N-X_r)\dd B^0_r
\end{equation}
gives the rate by the martingale strong law.

For $H_0\ge0$ both ends of the scale are infinite. The scale and speed criteria for recurrent one-dimensional diffusions \cite{IM} give recurrence and uniqueness of the invariant speed measure up to a factor. Its mass at the left end is finite exactly when $a>0$. In that case the ergodic theorem gives almost sure convergence of the empirical laws to normalized speed in the $Y$ coordinate. Under $y=\log(r/(N-r))$, $\mathrm dy/\mathrm dr=N/[r(N-r)]$, and transforming the speed density gives exactly \eqref{eq:pi}. At criticality the speed has infinite total mass, so there is no invariant probability on the interior. Along with the endpoint analysis, this identifies every invariant probability on $[0,N]$ by restricting it to the two invariant pieces $\{0\}$ and $(0,N)$.

For completeness, at criticality we justify the pathwise empirical limit on the closed interval. Write $Q_t$ for the scalar Feller semigroup. For $b>0$ and $\varphi\in C([0,N])$, the bounded variables
\[
 D_r=\varphi(X_{r+b})-Q_b\varphi(X_r)
\]
have conditional mean zero given the past through $r$. Thus $\E D_rD_j=0$ when $|r-j|\ge b$, and $\E|\int_0^T D_r\dd r|^2\le C_b T\|\varphi\|_\infty^2$. Chebyshev's inequality and Borel--Cantelli at $T=n^2$, then boundedness between consecutive squares, give $T^{-1}\int_0^T D_r\dd r\to0$ almost surely. Shifting the integral of $\varphi$ by $b$ costs at most $2b\|\varphi\|_\infty/T$ after division by $T$. Taking a countable dense family of tests and rational $b>0$ shows that every empirical limit is invariant, by continuity in time and the Feller property. Compactness and uniqueness of $\delta_0$ prove the assertion. Now \eqref{eq:scalarlog} gives the critical logarithmic rate.

The conclusions for $x=N$ follow by restarting at time one. Finally, Theorem~\ref{thm:inh}, already proved without using any scalar classification, applies to constant profiles. Their laws converge to the same limit from every $x>0$. This limit is determined by their Ces\`aro laws, which converge by the empirical limits and bounded convergence.
\end{proof}

\subsection{Synchronization of two scalar trajectories}
Order and convergence in distribution alone would not justify almost sure agreement of two solutions. We prove that agreement directly, including at the null recurrent threshold.

\begin{prop}\label{prop:gap}
Let $0<x<y\le N$, and use the same Brownian motion in $X^x$ and $X^y$. Then $X^y_t-X^x_t\to0$ almost surely. If $H_0>0$, then
\[
 \lim_{t\to\infty}\frac1t\log(X^y_t-X^x_t)=\chi<0
 \quad\text{a.s.},
\]
where $\chi$ is given by \eqref{eq:chi}.
\end{prop}

\begin{proof}
Put $U=X^x$, $V=X^y$. The difference satisfies a linear multiplicative equation with bounded coefficients, so $V_t>U_t$ for all finite $t$. For $H_0<0$ the conclusion follows from extinction. Suppose $H_0\ge0$. Starting at time one if necessary, let $Y<Z$ denote the logits of $U,V$. It\^o's formula and \eqref{eq:scale} show that
\[
 D_t=S(Z_t)-S(Y_t)>0,\qquad
 \mathrm dD_t=\tau\big[S'(Z_t)-S'(Y_t)\big]\dd B^0_t .
\]
It follows that $D_t$ has a finite limit and its total quadratic variation is finite almost surely. For random interior values at time one this argument is applied conditionally on those values.

Choose $R$ so large that $F_0<0$ on $[R,\infty)$. Then $S'$ is strictly increasing there. For any $\eps>0$,
\[
 \min_{r\in[R,R+1]}
 \big[S'(S^{-1}(S(r)+\eps))-S'(r)\big]>0
\]
by compactness. If $D_t\ge\eps$ eventually, this minimum bounds $S'(Z_t)-S'(Y_t)$ from below whenever $Y_t\in[R,R+1]$ at late times. Recurrence gives infinite occupation time of this interval. Indeed, start trials at successive hits of its midpoint separated by at least one unit of time. The strong Markov property gives the same strictly positive probability of staying in the interval for one unit at each trial. Infinitely many trials succeed almost surely. The resulting infinite bracket is impossible. Taking rational $\eps>0$ gives $D_t\to0$. Since $\inf_{\R}S'>0$ for $a\ge0$ and $l$ is Lipschitz, $V_t-U_t\to0$.

For the rate when $H_0>0$, direct subtraction gives
\begin{align}
 \mathrm d\log(V-U)
 &=\left[\beta(N-U-V)-\gamma-\tfrac12s^2(N-U-V)^2\right]\dd t
 \notag\\
 &\qquad +s(N-U-V)\dd B^0 .
 \label{eq:diff}
\end{align}
The bracket of the martingale is at most $s^2N^2t$. The drift differs from $f'(U)-\xi'(U)^2/2$ by at most a constant times $V-U$. Lemma~\ref{lem:regime} therefore identifies the limit as $\int_0^N(f'-\xi'^2/2)p\dd r$.

Differentiating \eqref{eq:pi} yields $(\xi^2p)'=2fp$. At zero, $fp=O(r^a)$, and at $N$ the exponential factor dominates every inverse power. The boundary term vanishes and all the integrals below are finite. Integration by parts now gives
\[
 \int_0^N(f'-\tfrac12\xi'^2)p\dd r
 =-\int_0^N\left(fp'+\tfrac12\xi'^2p\right)\dd r
 =-\tfrac12\int_0^N\left(\xi'+\xi p'/p\right)^2p\dd r .
\]
Equality to zero would make $\xi p$ constant on $(0,N)$, impossible since it is positive there and tends to zero at the endpoints. This proves strict negativity.
\end{proof}

\section{From scalar trajectories to spatial profiles}\label{sec:spatial}

\begin{proof}[Proof of Theorem~\ref{thm:hom}]
Constant initial data give constant solutions by uniqueness and $S_t\one=\one$. At time one, Lemma~\ref{lem:positive} and the scalar endpoint calculation give
\[
 \min\{\essinf_{x'\in D}u^v_1(x'),X^x_1\}>0
 \qquad\text{a.s.}
\]
For $c\in(0,N]$, let $Z^c$ solve \eqref{eq:scalar} from $c$ at time one, driven by the subsequent increments of $B^0$. For each rational $0<c<N$, comparison on the event that the displayed minimum exceeds $c$ gives simultaneously for all $t\ge1$
\begin{equation}\label{eq:sand}
 \diag(Z^c_t)\le u^v_t\le\diag(Z^N_t),\qquad
 Z^c_t\le X^x_t\le Z^N_t .
\end{equation}
Indeed the event is measurable at time one, and the positive-part estimate applies conditionally there. These countably many events cover a set of probability one. We may also impose the almost sure conclusions of Lemma~\ref{lem:regime} and Proposition~\ref{prop:gap} for all the indicated pairs on one full-probability set.

The uniform distance in \eqref{eq:synch} is bounded by $Z^N_t-Z^c_t$. Proposition~\ref{prop:gap} gives synchronization and the stated exponential bound in the positive recurrent case. When $H_0\le0$, the bounds $|D|Z^c_t\le m(u^v_t)\le |D|Z^N_t$ give the mass rates. They also give the corresponding rates for the sup norm after removal of $|D|$.

At criticality the upper solution converges to zero in probability and has time average tending to zero almost surely. Recurrence makes $Z^N$ visit arbitrarily small positive levels at unbounded times, and $Z^c$ visit levels arbitrarily close to $N$. The two inequalities in \eqref{eq:sand} therefore give the two uniform returns claimed in the theorem.

For $H_0>0$, synchronization combined with Lemma~\ref{lem:regime} gives convergence in law. The empirical assertion follows pathwise because for each bounded Lipschitz test the discrepancy between its spatial and constant-profile averages is at most its Lipschitz constant times
\[
 \frac{|D|^{1/2}}{T}\int_0^T\|u^v_t-\diag(X^x_t)\|_\infty\dd t\longrightarrow0.
\]
This bound holds simultaneously for all tests with Lipschitz constant at most one. The scalar empirical measures converge weakly on the compact interval.

Finally, every invariant law restricted and normalized off zero, when this is possible, is positive and invariant by \eqref{eq:mass}. Convergence from every nonzero initial profile forces this law to be $\diag_\#\pi$ if $H_0>0$ and rules it out otherwise. Conversely $\delta_0$ is invariant, and so is $\diag_\#\pi$ when defined. This proves the classification.
\end{proof}

\subsection{A finite-time bound on spatial fluctuations}
The preceding argument does not quantify the effect of the spectral gap on fluctuations at short times. A direct second-moment computation gives such an estimate.

\begin{prop}\label{prop:eta}
Under common noise, put
\[
 \eta=2\kappa\mu_1-2(\beta N-\gamma)-s^2N^2 .
\]
For every $v\in E$ and $t\ge0$,
\begin{equation}\label{eq:eta}
 \E\|Pu^v_t\|_2^2\le e^{-\eta t}\|Pv\|_2^2 .
\end{equation}
In particular $\eta>0$ gives exponential mean-square contraction of the spatial fluctuations.
\end{prop}
\begin{proof}
Apply the squared norm identity to modes $1,\ldots,j$ and take expectations. As in Lemma~\ref{lem:energy}, pass to the limit in the energy term by monotone convergence and in the remaining terms by bounded convergence. The function $F(t)=\E\|Pu_t\|_2^2$ is absolutely continuous and for almost every $t$,
\[
 F'(t)=\E\left[-2\kappa\|A^{1/2}Pu_t\|_2^2+
          2(Pu_t,f(u_t))_H+s^2\|Pg(u_t)\|_2^2\right].
\]
The spectral gap and the one-sided derivative bound $f'\le\beta N-\gamma$ imply
\[
 \|A^{1/2}Pu_t\|_2^2\ge\mu_1\|Pu_t\|_2^2,\qquad
 (Pu_t,f(u_t)-f(\bar u_t))_H\le(\beta N-\gamma)\|Pu_t\|_2^2 .
\]
Subtracting the constant $f(\bar u_t)$ leaves the inner product unchanged. Finally, $\|Pg(u_t)\|_2\le\|g(u_t)-g(\bar u_t)\|_2\le N\|Pu_t\|_2$. Thus $(e^{\eta t}F(t))'\le0$ almost everywhere, proving \eqref{eq:eta}.
\end{proof}

The distinction between the two rates is useful. For constant initial data $Pu_t=0$ identically, while two different constant profiles can still approach one another at rate $\chi$. For nonconstant profiles, $\eta$ controls a second moment from time zero. The bound $\chi$ concerns the almost sure asymptotic distance to a scalar trajectory.

\begin{remark}[No transmission noise]
When all $b_k$ vanish, the same positive-time comparison uses the logistic ordinary differential equation $\dot X=X(\beta N-\gamma-\beta X)$. From any nonzero initial profile the uniform limit is $\diag((N-\gamma/\beta)^+)$. The invariant laws are the mixtures of the point masses at zero and at this limit. At $\beta N=\gamma$ the scalar solution is $x/(1+\beta xt)$, so in this deterministic case the critical return to $N$ does not occur.
\end{remark}

\section{Numerical illustration}\label{sec:num}

We consider $D=(0,1)$, $\alpha=N=s=1$, $\kappa=0.2$ and
$v(x)=0.1(1+0.9\cos(\pi x))$. We use $M=32$ midpoint nodes $x_j=(j+1/2)/M$ for $0\le j<M$, a time step $\Delta=0.002$ and 400 paths for each parameter set. In each step all nodes receive the same increment $\Delta B$. At nodal value $r$ the reaction and noise update is
\[
 y=r+f(r)\Delta+g(r)\Delta B+
       \tfrac12g(r)(1-2r)\big((\Delta B)^2-\Delta\big).
\]
We transform the resulting vector by the midpoint cosine basis $1,\sqrt{2}\cos(k\pi x)$, $1\le k<M$, multiply coefficient $k$ by $e^{-0.2 k\pi\Delta}$, invert the transform and project each nodal value onto $[0,1]$. No projection changed a value in the reported runs.

Let $U_T$ be the final spatial mean on the grid, $R_T=T^{-1}\log(U_T/0.1)$ and $J_T$ the right-endpoint time average of the grid mean. In Table~\ref{tab:main} the comparison value for $U_T$ is the median of the interior invariant law. To compute it, the change of variable $y=r/(1-r)$ in \eqref{eq:pi} gives density proportional to $y^{a-1}(1+y)^2e^{-2\gamma y}$. This is a mixture of gamma laws with shapes $a,a+1,a+2$, common rate $2\gamma$ and weights proportional to $1,a/\gamma,a(a+1)/(4\gamma^2)$. For $R_T$ and $J_T$ the comparison values are the almost sure limits from Theorem~\ref{thm:hom}.

\begin{table}[htbp]
\centering
\caption{Path quantiles at the indicated horizon. The final column gives the theoretical comparison value for the selected statistic.}\label{tab:main}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrcrrrr@{}}
\toprule
$\beta$ & $\gamma$ & $H_0$ & $T$ & Statistic & 10\% & Median & 90\% & Theory\\
\midrule
2.0 & 1.0 & $0.5$ & 60 & $U_T$ & $0.0903$ & $0.4153$ & $0.6695$ & $0.4130$\\
1.2 & 0.4 & $0.3$ & 100 & $U_T$ & $0.2083$ & $0.6437$ & $0.8382$ & $0.6272$\\
2.0 & 2.0 & $-0.5$ & 60 & $R_T$ & $-0.6878$ & $-0.5259$ & $-0.3681$ & $-0.5000$\\
1.2 & 0.9 & $-0.2$ & 100 & $R_T$ & $-0.3403$ & $-0.2039$ & $-0.1004$ & $-0.2000$\\
1.2 & 0.7 & $0$ & 100 & $J_T$ & $0.0098$ & $0.1135$ & $0.2434$ & $0$\\
\bottomrule
\end{tabular}
\end{table}

In the two persistent examples $\eta$ is approximately $-1.7434$ and $-1.3434$, respectively. In both, the invariant median lies inside the empirical central 80\% interval. At criticality the medians of $J_T$ at $T=25,50,100$ are $0.1425$, $0.1271$ and $0.1135$. The terminal distribution remains broad at $T=100$, with 10th and 90th percentiles of $U_T$ approximately $4.60\times10^{-8}$ and $0.4032$.

\begin{table}[htbp]
\centering
\caption{Paired root mean square $L^2$ differences at time one for $(\beta,\gamma)=(2,1)$. The spatial reference uses 64 modes. The temporal reference uses step $0.0005$.}\label{tab:refine}
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}rr@{\hspace{12mm}}rr@{}}
\toprule
\multicolumn{2}{c}{Fixed $\Delta=0.002$}&\multicolumn{2}{c}{Fixed $M=32$}\\
\cmidrule(r){1-2}\cmidrule(l){3-4}
$M$& Difference & $\Delta$ & Difference\\
\midrule
4  & $7.249\times10^{-5}$  &0.008 & $3.637\times10^{-4}$\\
8  & $1.104\times10^{-7}$  &0.004 & $1.799\times10^{-4}$\\
16 & $5.326\times10^{-13}$ &0.002 & $7.746\times10^{-5}$\\
32 & $1.922\times10^{-14}$ &0.001 & $2.860\times10^{-5}$\\
\bottomrule
\end{tabular}
\end{table}

Each comparison in Table~\ref{tab:refine} uses the same 400 Brownian paths at both resolutions. We aggregate increments of length $0.0005$ and compare cosine interpolants by padding the shorter coefficient vector with zeros. The last spatial differences are close to floating-point precision. The paired differences measure finite-time sensitivity and give no bound on long-time bias.

\paragraph{Reproducibility.}
The supplement contains the C++17 simulator, the Python summary script, both path-level data files and the run instructions. Path $i$, $0\le i<400$, uses the MT19937-64 generator with seed $20261223+i$ and a Box--Muller transform. All parameter sets share the path of a given index. The reported quantiles describe variation across paths.

\section{Scope of the results}\label{sec:end}
For common noise, the threshold is independent of the fractional exponent and of the positive dispersal rate. Dispersal enters the proof by making a nonzero profile uniformly positive at a fixed time. The subsequent comparison uses only the scalar dynamics. This explains why the threshold does not involve the spectral gap, although the estimate \eqref{eq:eta} does.

With spatially varying noise, $\bar\rho$ measures the average pointwise variance, whereas the upper mass estimate retains only the constant component. A sharp criterion in the range $H_{\rm av}\le0<\Lambda$ remains to be determined in general. The uniqueness argument uses the constant component to change the transmission drift. It leaves open uniqueness for general nonconstant noise with $s=0$. On unbounded domains the uniform lower bound used for comparison can fail, and space--time white noise lies outside \eqref{eq:rho}.

\end{document}